\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{xcolor,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\definecolor{ink}{gray}{0.08}
\definecolor{mist}{gray}{0.89}
\definecolor{faint}{gray}{0.97}
\usepackage[colorlinks,allcolors=ink,bookmarksnumbered]{hyperref}
\tikzset{
  chart/.style={font=\small,>=Stealth,line width=.55pt},
  block/.style={draw=ink,fill=mist,minimum height=7.3mm,align=center,inner sep=3pt},
  probe/.style={draw=black!75,dashed,fill=white,minimum height=7.3mm,align=center,inner sep=3pt},
  plate/.style={draw=black!75,fill=faint,minimum height=7.3mm,align=center,inner sep=3pt},
  flowarrow/.style={->,draw=ink,line width=.75pt},
  mute/.style={font=\small\sffamily,text=black!85}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\FF}{\mathbb F}
\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}

\newcommand{\ii}{\mathrm i}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\smallhead}[1]{\smallskip\noindent\textbf{#1.}\enspace}

\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\allowdisplaybreaks[1]
\newcommand{\rbr}{\underline{R}_{\RR}}
\newcommand{\PaperTitle}{Exact Low-Rank Approximation Errors for Real Binary Harmonic Tensors}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{16}{20}\selectfont
  Exact Low-Rank Approximation Errors\\for Real Binary Harmonic Tensors}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 28 December 2026}

\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
How many real products approximate a tensor that is a sum of two
complex products? For every nonzero real symmetric trace-free tensor
of order $d$ on the plane, we prove that the infimum of the squared
relative Frobenius error with $k$ real products is
$\Pr\{\mathrm{Bin}(d-1,1/2)\ge k\}$. The factors may differ across slots.
A fixed relative tolerance in $(0,1)$ requires $d/2+O(\sqrt d)$ terms.
For $1\le k<d$, the minimizers over tensors of real border rank
at most $k$ form a $(d-1)$-torus with exactly $d$ symmetric points. We identify
these points with the closest binary forms having a real root of
multiplicity at least $d-k+1$. For $2\le k<d$, no sum of at most $k$
real products attains the infimum. In this range all $k$ coefficient
magnitudes diverge along every minimizing sequence of $k$-term sums
with unit factors. We give an explicit lower bound on their growth.
\end{abstract}

\section{Two complex products and a real approximation problem}\label{sec:intro}

Let $e_0,e_1$ be the coordinate basis of $\RR^2$. For $d\ge1$ consider
\[
 T_d(c)=\Real(c\,v^{\otimes d}),\qquad v=e_0+\ii e_1,\quad c\in\CC.
\]
Two complex products give $T_d(c)$ exactly. For $d=100$ and $c\ne0$, a sum of $62$
real products achieves relative Frobenius error at most $10\%$, and
no shorter real sum does.
The difference between these counts persists even if all factors
in a real product can vary independently. We compute the error at
every term count and describe every tensor that realizes it in the
closure.

For an array $X$ over $\FF=\RR$ or
$\CC$ indexed by binary words of length $d$, write $R_{\FF}(X)\le k$ when $X$ is a sum of at most $k$
products $a\mapsto\prod_{i=1}^d v_i(a_i)$ over $\FF$. The empty
sum gives zero. Write $\underline R_{\FF}(X)\le k$ for membership
in the closure of this set over the same field in the Frobenius norm
$\norm X_F^2=\sum_a|X(a)|^2$. For real $X$, write $X_{\CC}$ for its
complexification. A flattening groups a subset of the slots into a
row index and the other slots into a column index.

A binary tensor is an array on the plane in each slot. It is
\emph{harmonic} if symmetric and trace-free \cite[p.~4]{aad}.
Thus the entries with $00$ and $11$ in any two slots must sum
to zero when the other indices are fixed.

\begin{lemma}\label{lemma:harmonic}
For $d\ge1$ every real binary harmonic tensor is $T_d(c)$ for a
unique $c\in\CC$, and conversely.
\end{lemma}
\begin{proof}
Write $h_j$ for the entry of a symmetric tensor at any word with
$j$ ones. The trace conditions are $h_{j+2}=-h_j$ for $0\le j\le d-2$.
These are exactly the sequences $h_j=\Real(c\,\ii^j)$, with
$c=h_0-\ii h_1$. They give the entries of $T_d(c)$.
\end{proof}

\smallhead{The number of terms}
For integers $k\ge0$ put $B_{d,k}=\sum_{j=k}^{d-1}\binom{d-1}{j}$,
with empty tail zero. We allow independent factors in each slot.

\begin{theorem}[Real approximation]\label{thm:real}
For $d\ge1$, $c\in\CC$ and every integer $k\ge0$,
\begin{equation}\label{eq:separation}
 \inf_{R_{\RR}(Y)\le k}\norm{T_d(c)-Y}_F^2
 =\min_{\rbr(Y)\le k}\norm{T_d(c)-Y}_F^2
 = |c|^2 B_{d,k}.
\end{equation}
The infimum under the ordinary rank constraint is attained exactly when
$k=0$, $k=1$, $k\ge d$ or $c=0$. Every real flattening of $T_d(c)$
has rank at most two. For $c\ne0$ the real rank and real border rank
both equal $d$, whereas both complex ranks of $T_d(c)_{\CC}$ equal
two for $d\ge2$.
\end{theorem}

For $c\ne0$, dividing by $\norm{T_d(c)}_F^2=2^{d-1}|c|^2$ gives a
binomial tail. A fixed relative tolerance $\varepsilon\in(0,1)$
requires $d/2+O_\varepsilon(\sqrt d)$ real products. For $1\le k<d$
we describe the entire set of minimizers in the closure by one line
per slot subject to one phase equation (Theorem~\ref{thm:nearest}).

\smallhead{The size of the coefficients}
Fix $c\ne0$ and $2\le k<d$. Write
\begin{equation}\label{eq:gap}
 Y=\sum_{j=0}^{k-1}\lambda_j\bigotimes_{i=1}^d v_{ij},
 \qquad v_{ij}\in S^1\subset\RR^2,\quad \lambda_j\in\RR,\qquad
 \delta(Y)=\frac{\norm{T_d(c)-Y}_F^2}{|c|^2}-B_{d,k}.
\end{equation}
Zero coefficients are allowed. For $A\ge0$ let $G(A)$ denote the minimum of
$\delta(Y)$ subject to $|\lambda_j|\le A|c|$ for every $j$.
Let $G^{\rm sym}(A)$ be the corresponding minimum with a common
unit factor within each term, so each product is a symmetric power.
Both minima exist by compactness and are positive by nonattainment.
The excess in squared relative error is $2^{1-d}\delta(Y)$.

We can bound each coefficient from below independently of the others. For $\delta=\delta(Y)$ and $\Gamma=\binom{d-2}{k-1}$,
Theorem~\ref{thm:individual} gives
\[
 \frac{|\lambda_j|}{|c|}\ge(1-\sqrt\delta)
        \left(\frac{\Gamma}{4\delta}\right)^{(k-1)/2}
\]
for every $j$. In particular all terms must grow as $\delta\to0$.
The exact behavior of the constrained minimum for large $A$ is
studied separately in \cite{symmetry}.

\subsection{Relation to earlier results}\label{sec:related}

\smallhead{Ranks and one-term approximation}
Nie \cite[Theorem~1.1 and Proposition~1.2]{nie} uses $T_d(1)$
as a model for real border rank under bounds on all flattenings
and proves that its two real ranks are $d$. Pullagurla
\cite[Lemma~7(a)]{pull} gives real border rank $d$ even for
unrestricted products and a signed power decomposition for $c\ne0$,
$d\ge2$. The multilinear form
$(z_1,\ldots,z_d)\mapsto\Real(cz_1\cdots z_d)$ in the basis $1,\ii$
of $\CC$ gives $T_d(c)$. For ordinary rank see the quadratic extension
case of \cite[Corollary~8.3]{mult}, the multiplication results in
\cite[Lemma~7 and Corollary~11]{bms} and the moment tensors for
$t^2+1$ in \cite[Proposition~3.5]{li} for $d\ge3$.
See also \cite{bal} for comparisons between the fields.

At $c=1$ the associated binary form is the Chebyshev form.
Agrachev, Kozhasov and Uschmajew \cite[(0.1), Theorems~1.1 and 1.14]{aku}
study the best rank-one approximation ratio and give a signed power
decomposition. See also \cite[Theorem~3.5]{huang} on harmonic
forms and \cite[Theorem~2.2]{bs} on maximal real binary rank.
For $d=3$, nonattainment at $k=2$ for $c\ne0$ follows already from the
theorem of de Silva and Lim on real $2\times2\times2$ tensors of rank
three \cite[Theorem~8.1]{dsl}.

\smallhead{Symmetry of a closest tensor}
For one term see Friedland \cite[Theorem~9]{friedone}. For $m\ge2$, $d\ge3$ and
$2\le k\le N(m,d)$ in their notation, Friedland and Stawiska
\cite[Theorem~8.2]{fs} obtain a unique symmetric best approximation
of border rank at most $k$ on an open semialgebraic set of real
symmetric tensors of order $d$ on $\RR^m$. For $c\ne0$ and $1\le k<d$,
our nearest tensors in the real closure form a torus with
exactly $d$ symmetric points.

\smallhead{Distance and critical points}
Ottaviani and Tocino \cite[Theorem~1.1]{ot} relate critical rank-$k$
tensors of complex binary forms to the span of critical rank-one
tensors. Draisma, Ottaviani and Tocino
\cite[Theorem~1.1 and Corollaries~1.2--1.3]{dot} treat sufficiently
general tensors, with dimension conditions for the spanning result.
Here we seek global minima for a specific family in the real Euclidean
closure. The distinction between fields matters even for $k=2$.
By Theorem~\ref{thm:real}, if $d>2$ and $c\ne0$, the target itself
has complex rank two but lies outside this real closure.

Raffalli \cite[Fact~8.1]{raff} computes the Bombieri distance of
$\Real((x+\ii y)^d)$ to the real discriminant. Kozhasov, Mourrain
and Parusi\'nski \cite[Propositions~3.2--3.3]{kmp} give projection
formulas for higher discriminants and osculating varieties.
For $d\ge3$ their Theorem~5.3 proves extremality of the Chebyshev form for
distance to the ordinary real discriminant among real-rooted binary
forms of the same Bombieri--Weyl norm.
Corollary~\ref{cor:bombieri} evaluates the distance for this family
and identifies all the closest forms with the symmetric members
of our full nearest set.

\smallhead{Diverging terms}
For divergence of the largest coefficient under rank jumps
or nonattainment, see de Silva and Lim \cite[Proposition~4.8]{dsl}
and Zhou, Wong and He \cite[Example~1 and Theorem~1]{zhou}.
For three-way tensors, Stegeman and De Lathauwer
\cite[Theorem~2.2]{stegeman} study alignment in each slot when all
coefficients diverge and the limit has higher rank. Their result
covers two terms and, for almost all such limits, three terms.

Hackbusch studies approximation of a fixed higher-rank limit by
two or three products. For norm error $\eta\to0$, see
\cite[Theorem~4.1 and (4.1)]{hack2} and
\cite[Theorem~1.2]{hack3} for the obstructions to a largest term
norm of $o(\eta^{-1/2})$ and $o(\eta^{-1/3})$, respectively.
For divergence exponents of complex matrix pencils see also
\cite[abstract]{torregrosa}. Here the target lies at positive
distance from the rank constraint. Our bounds on every coefficient
use the excess $\delta$ in squared error and allow the nearest
tensor to vary.

\subsection{Proof strategy}\label{sec:guide}

A perpendicular contraction removes one product and gives Pascal's
recurrence for the squared error. Equality determines one line per
slot (Sections~\ref{sec:real}--\ref{sec:nearest}). Sections~\ref{sec:accuracy}
and~\ref{sec:divergence} quantify the number and size of the terms.

\section{The error at every real rank}\label{sec:real}

\subsection{An orthogonal split}

We first prove the lower bound in \eqref{eq:separation}. For a real
two-vector $x$ write $x^\perp=(-x_1,x_0)$ and $z(x)=x_0+\ii x_1$.
Fixing all but one index of $T_d(c)$ gives a pair
$(\Real\zeta,-\Imag\zeta)$ with $\zeta$ equal to $c$ times a power of $\ii$.
Thus $\norm{T_d(c)}_F^2=2^{d-1}|c|^2$. For $d\ge2$, contraction in
one slot gives
\[
 C_xT_d(c)=T_{d-1}(z(x)c),\qquad
 \norm{C_xE}_F^2+\norm{C_{x^\perp}E}_F^2=\norm{x}^2\norm{E}_F^2
\]
for any real array $E$ of this format. The second identity holds
column by column in the corresponding singleton flattening.

Induct on $d$. At $k=0$ the only sum is zero and $B_{d,0}=2^{d-1}$.
For $k\ge d$ nonnegativity suffices. This covers $d=1$.
Suppose $1\le k<d$ and write $Y$ as a sum of at most $k$ products.
As in the contraction argument of \cite[Proposition~1.2]{nie},
choose a unit vector $u$ along the first factor of one term.
If that factor is zero or the sum is empty, take any unit $u$.
Contraction along $w=u^\perp$ leaves at most $k-1$ terms and
along $u$ at most $k$. Both new amplitudes have modulus $|c|$.
With $E=T_d(c)-Y$, the two bounds add to give
\begin{equation}\label{eq:pascal}
 \norm{E}_F^2
 =\norm{C_uE}_F^2+\norm{C_wE}_F^2
 \ \ge\ |c|^2(B_{d-1,k}+B_{d-1,k-1})=|c|^2 B_{d,k}
\end{equation}
by Pascal's identity. Continuity extends the bound to the closure.

\subsection{Truncation in a rotated basis}

To reach this bound we need only the coefficients of low degree in
one product curve. Choose a unit vector $u_i$ in each slot, put
$w_i=u_i^\perp$ and define
\[
 U(t)=\bigotimes_{i=1}^d (u_i+t w_i),\qquad
 a_j=\Real\left(c\,\ii^j\prod_i z(u_i)\right).
\]
A word of weight $j$ uses $w_i$ in $j$ slots and $u_i$ elsewhere.
Its coordinates in $U(t)$ and $T_d(c)$ are $t^j$ and $a_j$, since
$z(w_i)=\ii z(u_i)$. With $S_j=[t^j]U(t)$, this gives
\begin{equation}\label{eq:trunc}
 T_d(c)=\sum_{j=0}^d a_j S_j,\qquad
 Y_u=\sum_{0\le j<k} a_j S_j .
\end{equation}

For $1\le k\le d$ the truncation $Y_u$ has real border rank at most $k$.
Indeed, let $L_\ell$ be the Lagrange basis polynomials for
$0,\ldots,k-1$. As real $t\ne0$ tends to zero,
\[
 \sum_{\ell=0}^{k-1}
   \left(\sum_{j=0}^{k-1}a_j\,t^{-j}[x^j]L_\ell(x)\right)U(t\ell)
   \longrightarrow Y_u .
\]
In weight $b<k$, interpolation of $x^b$ gives exactly $a_b$.
If $b\ge k$, each summand contains a positive power $t^{b-j}$.
This proves convergence in every coordinate.

There are $\binom dj$ words of weight $j$, and
$a_j^2+a_{j+1}^2=|c|^2$. A second application of Pascal's identity gives
\begin{equation}\label{eq:tail}
\begin{aligned}
 \norm{T_d(c)-Y_u}_F^2
 &=\sum_{j=k}^d\binom dj a_j^2\\
 &=\binom{d-1}{k-1}a_k^2+
   \sum_{j=k}^{d-1}\binom{d-1}{j}(a_j^2+a_{j+1}^2)\\
 &=\binom{d-1}{k-1}a_k^2+|c|^2B_{d,k}.
\end{aligned}
\end{equation}
Figure~\ref{fig:error} shows why just one coefficient needs attention.
Choose the frames so that $a_k=0$. For $c\ne0$, take
$z(u_1)=\ii|c|/(c\,\ii^k)$ and all other $z(u_i)=1$.
This proves both equalities in \eqref{eq:separation} by continuity.
At $k=0$ use the empty sum. An exact sum below handles $k>d$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
 \node[mute] at (6.53,1.12) {weight in the last $d-1$ slots};
 \node[anchor=east] at (1.45,.36) {slot 1};
 \node[anchor=east] at (1.45,-.48) {$u_1$};
 \node[anchor=east] at (1.45,-1.35) {$w_1$};
 \foreach \x/\lab in {2.45/k-1,4.6/k,6.75/k+1,10.6/d-1}
   \node at (\x,.36) {$\lab$};
 \node[probe,minimum width=18mm] at (2.45,-.48) {$a_{k-1}$};
 \node[block,minimum width=18mm] at (2.45,-1.35) {$a_k$};
 \foreach \x/\la/\lb in {4.6/k/k+1,6.75/k+1/k+2,10.6/d-1/d}{
   \draw[fill=faint] (\x-.90,-.11) rectangle (\x+.90,-1.72);
   \node at (\x,-.48) {$a_{\la}$};
   \node at (\x,-1.35) {$a_{\lb}$};
 }
 \node at (8.66,-.90) {$\cdots$};
 \draw (3.70,-1.9)--++(0,-.17)-|(11.50,-1.9);
 \node at (7.6,-2.45) {each column contributes $|c|^2$ per word};
 \node at (2.45,-2.45) {set $a_k=0$};
 \draw[flowarrow] (2.45,-2.19)--(2.45,-1.74);
\end{tikzpicture}
\caption{Pairing the discarded coordinates in \eqref{eq:tail}.
Illustration for $1\le k\le d-4$. Columns group words by weight
in the last $d-1$ slots. The dashed entry is retained. The shaded
entry beneath it is the only unpaired contribution per word of
weight $k-1$ in those slots. The arrow marks the phase choice.}
\label{fig:error}
\end{figure}

\subsection{Attainment and exact ranks}\label{sec:attainment}

For an exact real sum interpolate $V(Z)=(e_1+Ze_0)^{\otimes(d-1)}$
at $0,\ldots,d-1$ with Lagrange polynomials $L_j$. Since
$v=\ii(e_1-\ii e_0)$, we have
\[
 T_d(c)=\sum_{j=0}^{d-1}
    \Real\!\big(c\,\ii^{d-1}L_j(-\ii)v\big)\otimes V(j).
\]
For $c\ne0$, the positive error at $k=d-1$ gives both real ranks.
The infimum is attained for $k\ge d$ and also for
$k=0$ or $c=0$. At $k=1$ the truncation is already one product.

For the remaining cases fix $k\ge2$ and $c\ne0$. In \eqref{eq:pascal}
the term with budget $k$ propagates strictness from order $d-1$ to
order $d$ whenever $d>k+1$. It suffices to exclude equality when
$d=k+1$. Suppose $\norm{E}_F^2=|c|^2$. For the first vector $x$ of
any summand of $Y$, contraction by $x^\perp$ removes that term.
The lower bound at order $d-1$ and budget $d-2$ gives
\[
 \norm{C_xE}_F^2+\norm{C_{x^\perp}E}_F^2
  =\norm{x}^2|c|^2\le\norm{C_{x^\perp}E}_F^2.
\]
Hence every such $x$ is orthogonal to every first-slot column of $E$.
Take a nonzero such column $h$. Then $C_hY=0$, so
\[
 2^{d-2}\norm{h}^2|c|^2
 =\norm{C_hT_d(c)}_F^2
 =\norm{C_hE}_F^2\le\norm{h}^2|c|^2,
\]
impossible for $d\ge3$.

Finally, $T_d(c)_{\CC}$ is half the sum of $c\,v^{\otimes d}$
and its conjugate. Every real flattening has rank at most two since
$\Real(AB)=\Real A\Real B-\Imag A\Imag B$ separates its two sides.
If the complex border rank were at most one, every flattening
would have rank at most one, by closedness of the matrix rank constraint.
Each real flattening would then also have rank at most one since
extending scalars preserves matrix rank. In each slot project onto the column space of its singleton
flattening. Each projection fixes the tensor. Together they confine
it to a product of spaces of dimension at most one, giving real
rank at most one. This contradicts the real rank for $d\ge2$ and
$c\ne0$ and completes the proof of Theorem~\ref{thm:real}.

\phantomsection\label{ex:four}
\smallhead{Four factors}
In standard bases $T_4(\ii)=-S_1+S_3$. Among tensors of real
border rank at most two, one nearest tensor is
\[
 -S_1=\lim_{t\to0}
   \frac{e_0^{\otimes4}-(e_0+t e_1)^{\otimes4}}{t}.
\]
The residual has squared norm $4$, half the squared norm of the
target. Every sum of two real products has strictly larger error.

\section{All nearest tensors in the real closure}\label{sec:nearest}

Fix $c\ne0$ and $1\le k<d$. Call a minimizer under the border rank
constraint in \eqref{eq:separation} a nearest tensor. For $d=3$
and $k=1$, Friedland \cite[Theorem~11]{friedone} already describes
two free directions and three symmetric solutions.

\begin{theorem}\label{thm:nearest}
The nearest tensors are exactly the truncations $Y_u$ in
\eqref{eq:trunc} with $a_k=0$. Each has real border rank $k$
and determines the lines $\RR u_i$ uniquely. The set of these tensors
is homeomorphic to $(S^1)^{d-1}$. Exactly $d$ are symmetric, each
a limit of sums of $k$ signed real symmetric powers.
\end{theorem}

\subsection{A line in each slot}

Let $Y$ be nearest, $E=T_d(c)-Y$. Since
$B_{d,k-1}-B_{d,k}=\binom{d-1}{k-1}>0$, the border rank of $Y$
is exactly $k$, in agreement with \cite[Theorem~2.3]{ss}.
Choose a sequence $Y_\nu\to Y$ of sums of at most $k$ products.
Eventually each sum requires $k$ nonzero terms, since otherwise a
subsequence would put $Y$ in the closure for $k-1$. Pass to a
subsequence on which the unit directions of all $kd$ factors converge,
using compactness. The coefficients need not converge.

Fix one slot. For all real two-vectors $x$, contraction preserves
the border rank upper bound by continuity, so
\begin{equation}\label{eq:excess}
 Q(x)=\norm{C_xE}_F^2-|c|^2 B_{d-1,k}\norm{x}^2\ge0.
\end{equation}
If $u$ is the limiting unit direction of one term in this slot,
contract $Y_\nu$ perpendicular to the corresponding factor. The
result loses that term and tends to $C_wY$ with $w=u^\perp$.
Hence $\rbr(C_wY)\le k-1$. Applying the two bounds in
\eqref{eq:pascal} to these contractions of $Y$ leaves no slack, so
\[
 Q(u)=0,\qquad Q(w)=|c|^2\binom{d-2}{k-1}>0 .
\]
The quadratic form $Q$ has just one zero line. Indeed, if $Q(x)=0$
and $x=a u+b w$, then
$Q(x-a u)+Q(x+a u)=2Q(x)+2a^2Q(u)=0$. Nonnegativity gives
$b^2Q(w)=0$. Thus all limiting directions in the slot lie on
the same line $\RR u$, determined by $E$. Do this in each slot,
obtaining a frame $(u_i,w_i)$ with $w_i=u_i^\perp$.

\subsection{Which coefficients can survive?}

We claim that $Y$ vanishes at every word of weight at least $k$
in the limiting frames.

Fix such a word. Assign to each term a distinct slot marked $w_i$,
as in Figure~\ref{fig:lines}. In each remaining slot
choose any term. Keep these choices fixed as $\nu$ varies.
Let $h_{\nu,i}$ be the unit direction in slot $i$ of the chosen term of
$Y_\nu$. Test the word in the frames $(h_{\nu,i},h_{\nu,i}^\perp)$.
Each term gives a zero inner product in its assigned slot. Since the limiting lines
agree across terms, the test word tends to the prescribed word
up to sign. Passing to the limit gives the desired zero coordinate.
Pullagurla \cite[Lemma~9]{pull2} uses distinct slots to prove that
unrestricted and signed symmetric border ranks agree for real binary
forms. Here the residual first determines the common lines.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
 \node[mute,anchor=east] at (0,.89) {test word};
 \foreach \x/\lab in {1/u_1,2.2/w_2,3.4/w_3,4.6/u_4,5.8/w_5,7/w_6}
   \node at (\x,.89) {$\lab$};
 \foreach \y/\t in {0/1,-.66/2,-1.32/3}{
   \node[anchor=east,mute] at (0,\y) {term \t};
   \foreach \x in {1,2.2,3.4,4.6,5.8,7}
     \draw[fill=faint] (\x-.58,\y-.30) rectangle (\x+.58,\y+.30);
 }
 \foreach \x/\y in {2.2/0,3.4/-.66,5.8/-1.32}{
   \draw[dash pattern=on 2pt off 1.5pt] (\x,.60)--(\x,\y+.23);
   \node[fill=mist,draw,circle,inner sep=1pt] at (\x,\y) {$\perp$};
 }
 \foreach \y in {0,-.66,-1.32}
   \draw[flowarrow] (7.8,\y)--(8.6,\y) node[right] {$0$};
 \node[anchor=west,align=left] at (9.5,-.66)
   {a zero factor\\in each term};
\end{tikzpicture}
\caption{A test of weight four against three products in six slots,
for illustration. The header gives the limiting directions up to
sign. Each dashed line assigns a slot to a term.
The test vector in that column is perpendicular to the marked
factor. At each $\nu$ the three rows use a single test word built
from the factors of $Y_\nu$. Slot six adds to the weight but is
free to use any term's frame. The arrows show the evaluations
before taking the limit.}
\label{fig:lines}
\end{figure}

By orthogonality, the squared error of $Y$ is now
$\norm{T_d(c)-Y_u}_F^2+\norm{Y-Y_u}_F^2$. Equation~\eqref{eq:tail}
forces both $a_k=0$ and $Y=Y_u$. The converse follows from
Section~\ref{sec:real}. To see that \emph{every} representing frame
for such a truncation gives the recovered lines, contract $Y_u$
against $w_i$. This picks out the words using $w_i$, leaving
the truncation of the contracted target to weights below $k-1$.
Its real border rank is at most $k-1$, so the same zero-line
argument applies.

\subsection{The torus and its symmetric points}

Reversing $u_i$ reverses $w_i$ as well. The corresponding two
signs in the coordinate and the basis tensor cancel in $Y_u$.
The line is encoded by $x_i=z(u_i)^2\in S^1$, or by an angle
modulo $\pi$. With $\tau=c\,\ii^k$, the condition $a_k=0$ is
\begin{equation}\label{eq:phase}
 \prod_i x_i=-\overline{\tau}/\tau .
\end{equation}
Indeed $\tau\prod_i z(u_i)$ must be the negative of its conjugate.
Choose $x_2,\ldots,x_d$ freely and solve for $x_1$. This yields
a bijection onto the nearest tensors. It is continuous because
$Y_u$ is continuous in the unit vectors and descends through the
coordinatewise squaring map, a quotient map by compactness and the
Hausdorff property. A continuous bijection from a compact space to a
Hausdorff space is a homeomorphism.

Permuting slots permutes the lines and carries the truncation to the
corresponding truncation. Uniqueness therefore makes symmetry
equivalent to $x_1=\cdots=x_d=x$. The equation $x^d=-\overline\tau/\tau$
has exactly $d$ solutions on the circle, obtained by multiplying any
one root by the $d$th roots of unity. For each such solution take
all $u_i$ equal. Every sample $U(t\ell)$ used in Section~\ref{sec:real}
is then a real symmetric power with a real coefficient of either
sign. This proves Theorem~\ref{thm:nearest}.

Theorem~\ref{thm:real} already forces the largest coefficient to diverge.
Section~\ref{sec:divergence} gives a rate for every term.

\begin{corollary}[Bounded coefficients]\label{cor:gap}
For $c\ne0$, $2\le k<d$ and every finite $A\ge0$,
$0<G(A)\le G^{\rm sym}(A)$. Along any minimizing sequence for
\eqref{eq:separation} of normalized sums~\eqref{eq:gap} with
unrestricted coefficients, $\max_j|\lambda_j|$ tends to infinity.
\end{corollary}
\begin{proof}
The error is continuous on the compact parameter space
$[-A|c|,A|c|]^k\times(S^1)^{kd}$. Its minimum there is strictly above
the infimum by Theorem~\ref{thm:real}. Thus each fixed coefficient
bound is eventually exceeded. The symmetric minimum uses only
$k$ unit directions and satisfies the same lower bound.
\end{proof}

\subsection{Binary forms with a multiple real root}

For symmetric $Y$ define its diagonal evaluation by
$F_Y(x,y)=\langle Y,(xe_0+ye_1)^{\otimes d}\rangle$.
Writing $q_j$ for the common entry of weight $j$ in standard bases,
we have
\[
 F_Y(x,y)=\sum_{j=0}^d f_j x^{d-j}y^j,\qquad
 f_j=\binom dj q_j,\qquad
 \norm{F_Y}_{B}^2=\sum_{j=0}^d\frac{f_j^2}{\binom dj}
 =\norm Y_F^2 .
\]
Thus binary forms with the Bombieri--Weyl norm correspond isometrically
to symmetric tensors. In particular
$F_{T_d(c)}(x,y)=\Real(c(x+\ii y)^d)$.

Let $\mathcal D_r$ consist of forms with a real projective root
of multiplicity at least $r$, including the zero form. For a unit
vector $u$ and $w=u^\perp$, a root at $[w]$ has this property
when $F(tu+w)$ is divisible by $t^r$, or equivalently
$F(xu+yw)=x^r g(x,y)$ with $g$ homogeneous of degree $d-r$.
These frames cover all real projective points.

\begin{corollary}[Bombieri distance]\label{cor:bombieri}
Let $c\ne0$, $1\le k<d$ and $r=d-k+1$. Then
\[
 \min_{F\in\mathcal D_r}\norm{F_{T_d(c)}-F}_B
 = |c|\sqrt{B_{d,k}} .
\]
The closest forms are exactly the $d$ symmetric nearest tensors of
Theorem~\ref{thm:nearest} under diagonal evaluation. Each has a real
root of multiplicity exactly $r$.
\end{corollary}
\begin{proof}
In the common frame $(u,w)$, the coefficient of $t^{d-j}$ in
$F_Y(tu+w)$ is $\binom dj$ times the rotated entry of weight $j$.
Divisibility requires exactly that the entries of weights $j\ge k$
vanish. The squared error splits as
\[
 |c|^2B_{d,k}+\binom{d-1}{k-1}a_k^2+\norm{Y-Y_u}_F^2
\]
by \eqref{eq:tail}, with $Y_u$ the common-frame truncation.
The minimum requires and is attained by $a_k=0$ and $Y=Y_u$.
These are precisely the symmetric solutions in Theorem~\ref{thm:nearest}.
Since $a_{k-1}^2=|c|^2$, the coefficient of $t^r$ is nonzero.
\end{proof}

For $d\ge3$ this projection is the binary case of
\cite[Proposition~3.2]{kmp}, with discriminant order $d-k$ in the
notation of that paper. Its osculating description
\cite[Proposition~3.3]{kmp} uses order $k-1$ about the line $[u]$.
At $k=d-1$ we have $r=2$. The distance to the ordinary real
discriminant is then $|c|$. For $c=1$ this recovers Raffalli's value of one
\cite[Fact~8.1]{raff} for the extremal form of \cite[Theorem~5.3]{kmp}
in the range $d\ge3$.

\section{The number of terms at fixed accuracy}\label{sec:accuracy}

Assume $c\ne0$ and put $N=d-1$. On the uniformly distributed
binary words of length $N$, let $Z$ count the ones. Exactly
$\binom Nj$ words have weight $j$, so $Z$ has the fair binomial law.
By Theorem~\ref{thm:real},
\begin{equation}\label{eq:relative}
 \inf_{R_{\RR}(Y)\le k}
 \frac{\norm{T_d(c)-Y}_F^2}{\norm{T_d(c)}_F^2}
 =2^{-N} B_{d,k}=\Pr(Z\ge k)=:p_k.
\end{equation}
In the closure this is a minimum. The infimum of the relative
error itself is $\sqrt{p_k}$. We have $p_k\ge1/2$ exactly when
$2k\le d$. Indeed, the tail is zero for $k\ge d$. On $0,\ldots,d$ it
decreases strictly and $B_{d,k}+B_{d,d-k}=2^{d-1}$ by symmetry.

For $\varepsilon\ge0$ define $m_\varepsilon$ to be the least number
of real products giving relative error at most $\varepsilon$.
There is an exact test for a budget $k$. If $p_k<\varepsilon^2$ it
suffices, and if $p_k>\varepsilon^2$ it fails. At equality the
answer depends on attainment. In particular,
\begin{equation}\label{eq:threshold}
 p_k=\varepsilon^2,\quad 2\le k<d
 \quad\Longrightarrow\quad m_\varepsilon=k+1
\end{equation}
because the tail decreases strictly until it reaches zero.

\begin{corollary}\label{cor:accuracy}
For $0<\varepsilon<1$ put $\mu=\min\{\varepsilon^2,1-\varepsilon^2\}$.
Then
\[
 \left|m_\varepsilon-\frac d2\right|
 \le\frac{1+\sqrt{d-1}/\sqrt\mu}{2},
 \qquad m_\varepsilon=\frac d2+O_\varepsilon(\sqrt d).
\]
\end{corollary}
\begin{proof}
Pascal's rule gives $\sum_j\binom Nj(2j-N)^2=N2^N$ by induction.
Indeed each old deviation $x$ contributes squares of $x-1$ and
$x+1$, totaling $2x^2+2$. Consequently
\[
 p_j(2j-N)^2\le N\quad(2j\ge N),\qquad
 (1-p_j)(N-2j)^2\le N\quad(2j\le N)
\]
by summing over the corresponding tail. Write $m=m_\varepsilon$.
Since the zero sum has relative error one, $m\ge1$.
Feasibility at $m$ gives $p_m\le\varepsilon^2$, and failure at $m-1$
gives $p_{m-1}\ge\varepsilon^2$. Thus both $N-2m$ and $2(m-1)-N$ are
at most $\sqrt{N}/\sqrt\mu$, using the tail bounds when these
expressions are positive. Substitute $d=N+1$.
\end{proof}

\begin{table}[!ht]
\centering
\caption{Infimum of relative Frobenius error in percent for $d=100$
and $c\ne0$, rounded to two decimal places. The percentages use
$\sqrt{p_k}$.}
\label{tbl:accuracy}
\smallskip
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}
\toprule
Real products $k$ & 40 & 50 & 55 & 60 & 61 & 62 & 69 & 100\\
\midrule
Infimum (\%) &98.90&70.71&39.68&14.81&11.52&8.78&0.74&0\\
\bottomrule
\end{tabular*}
\end{table}

In Table~\ref{tbl:accuracy} the infimum drops from about $11.52\%$
at $k=61$ to about $8.78\%$ at $k=62$. Neither infimum is attained.
Since $10\%$ lies strictly between them, $m_{0.1}=62$. The complex
rank of the same target is two.

\section{How fast must each coefficient grow?}\label{sec:divergence}

For $c\ne0$ and $2\le k<d$, consider any sum in \eqref{eq:gap}. Write $\delta=\delta(Y)$
and $\Gamma=\binom{d-2}{k-1}\ge1$.

\begin{theorem}[Individual coefficients]\label{thm:individual}
Every sum in \eqref{eq:gap} satisfies $\delta>0$ and
\[
 \frac{|\lambda_j|}{|c|}\ \ge\
 (1-\sqrt\delta)\left(\frac{\Gamma}{4\delta}\right)^{(k-1)/2}
 \qquad (0\le j<k).
\]
In particular $\min_j|\lambda_j|\to\infty$ whenever $\delta\to0$.
\end{theorem}

\begin{proof}
Strict positivity follows from Theorem~\ref{thm:real}.
Fix a slot and take the quadratic form $Q$ of \eqref{eq:excess}
for $E=T_d(c)-Y$. For any factor $u$ of any term in this slot,
contraction along $u^\perp$ removes that term. Hence
$Q(u^\perp)\ge |c|^2\Gamma$. Since
$Q(u)+Q(u^\perp)=|c|^2(\Gamma+\delta)$, we have $Q(u)\le|c|^2\delta$.
For a second factor $v=a u+b u^\perp$ in this slot,
the parallelogram identity and $Q\ge0$ give
\[
 b^2 Q(u^\perp)=Q(v-a u)
 \le 2Q(v)+2a^2Q(u)\le4|c|^2\delta .
\]
Consequently in every slot we have
\begin{equation}\label{eq:across}
 \big|\langle v_{ij},v_{i\ell}^\perp\rangle\big|
 \le q,\qquad q=\sqrt{4\delta/\Gamma}.
\end{equation}

Fix $j$. Use the first $k-1$ slots to eliminate all terms except
$j$, assigning one slot to each other term. Keep terms with zero coefficients
until their assigned contractions. At order $m$ and budget $s$,
contract along the perpendicular to the designated factor.
The target amplitude retains modulus $|c|$. The complementary
branch has error at least $|c|^2B_{m-1,s}$ in squared norm, so
\eqref{eq:pascal} leaves excess at most $\delta$ for budget $s-1$.
Figure~\ref{fig:isolate} tracks this choice through the contractions.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[chart]
 \node[block,minimum width=22mm] (o) at (0,0) {$(d,k)$};
 \node[block,minimum width=30mm] (p) at (4.3,0) {$(d-1,k-1)$};
 \node[block,minimum width=30mm] (r) at (10.9,0) {$(d-k+1,1)$};
 \node[probe,minimum width=30mm] (c) at (4.3,-1.44) {$(d-1,k)$};
 \draw[flowarrow] (o)--node[above] {$u^\perp$} (p);
 \draw[flowarrow] (o.south) |- node[pos=.71,above] {$u$} (c.west);
 \draw[flowarrow] (p)--node[above] {$k-2$ more steps}
    node[below] {$\text{excess}\le\delta$} (r);
 \node[anchor=west] at (6.07,-1.44)
    {squared error $\ge |c|^2 B_{d-1,k}$};
 \node[above=1mm of o,mute] {start};
 \node[above=1mm of p,mute] {one term removed};
 \node[above=1mm of r,mute] {only term $j$ left};
\end{tikzpicture}
\caption{Isolating term $j$ for $2\le k<d$. Boxes give order and
term budget. In the first slot $u$ belongs to a different term.
The lower bound beside the dashed box controls the excess along the top row. Each
elimination multiplies the surviving coefficient in absolute value
by at most $q$ from \eqref{eq:across}. For $k=2$ the first
elimination already isolates $j$.}
\label{fig:isolate}
\end{figure}

At order $m=d-k+1$ the last product has absolute coefficient
$R\le|\lambda_j|q^{k-1}$ by \eqref{eq:across}.
In frames aligned with its factors, only its all-zero coordinate
survives, and the corresponding target entry has magnitude at most
$|c|$. Thus the final squared error is at least
\[
 2^{m-1}|c|^2+R^2-2|c|R
 = |c|^2 B_{m,1}+(R-|c|)^2 .
\]
It follows that $|\lambda_j|q^{k-1}\ge R\ge(1-\sqrt\delta)|c|$.
Dividing by $q^{k-1}$ proves the bound, which is useful for $\delta<1$
and tends to infinity as $\delta\to0$.
\end{proof}

\smallhead{Formalization and assistance}
The distribution at
\href{https://github.com/ixixi/flattening-border-rank/tree/v1.2.1}{%
\texttt{ixixi/flattening-border-rank}, tag \texttt{v1.2.1}},
contains this paper, the matching statement index
\texttt{FORMALIZATION.md} and checks in \texttt{checks/Verify.lean}.
The \href{https://github.com/ixixi/flattening-border-rank/tree/827d6e6cb16712d6fda4d5f9957e68de27e23f2f/FlatteningBorderRank}{%
Lean source at commit \texttt{827d6e6cb167}} uses the conventions of \cite{sim}.

AI systems contributed to proofs, literature searches, formalization,
writing, diagrams and typesetting. An AI-generated note supplied the binomial error
formula and proposed the classification of nearest tensors. The
coefficient estimates also draw on an AI-generated note on constrained
approximation. AI feedback helped clarify the examples.

\end{document}